\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[margin=0.8in]{geometry}
\usepackage[hidelinks]{hyperref}
\newcommand{\TP}{\operatorname{TP}_1}
\begin{document}
\begin{center}
{\Large\bfseries An unbalanced bipartite counterexample to the\\
Beers--Botnan total persistence conjecture\par}
\medskip
Nazeeh Abdul-Hadi\\
November 29, 2026
\end{center}
\begin{abstract}
An edgewise filtration of the complete graph on twelve vertices through
$K_{5,7}$ has total first-homology persistence $520$ over every field.
The Section~7 extremal filtration of Beers and Botnan has total $519$.
This disproves Conjecture~34 of their SoCG paper. The unbalanced filtration
sacrifices one birth and gains enough persistence after the bipartite stage
to offset the loss.
\end{abstract}

\section{The comparison}
Fix a field $k$. Starting with twelve isolated vertices, order the $66$ edges
of $K_{12}$ and let $G_m$ contain the first $m$. Write $X(G)$ for the flag
complex of $G$ and $b(G)=\dim_k\widetilde H_1(X(G);k)$. With the indexing
of Beers and Botnan~\cite{BB}, the quantity to maximize is
\[
  \TP(G_\bullet)=\sum_{m=1}^{66} b(G_m).
\]
Indeed each barcode interval $[s,t)$ contributes $t-s$ summands.
Theorem~31 of~\cite{BB} optimizes this quantity among filtrations with the
maximum number of degree-one bars. Those filtrations must pass through the
balanced Tur\'an graph (Corollary~25). Conjecture~34 proposes that their
best total is also optimal without the bar-count constraint.

\paragraph{Theorem.}
There is an edgewise filtration of $K_{12}$ whose total exceeds that
of every Section~7 extremal filtration in~\cite{BB} by one, over every field.

\paragraph{Cross edges.}
Label the vertices $1,\ldots,12$. In the balanced construction take $A$ to be
the odd vertices. In the competitor take $A=\{1,3,5,7,9\}$. In each case
let $B$ be the complement. Insert all cross edges first, ordered by their
larger endpoint and, within a tie, by their smaller endpoint. For the balanced
partition this is Definition~13 of~\cite{BB} up to relabeling.
The first $v$ vertices span a complete bipartite graph once the last edge
with larger endpoint $v$ has appeared. At every intermediate step all
nonisolated vertices form one component. There are no triangles, so after
an edge with larger endpoint $v$ is inserted at step $m$ the first Betti
number is $m-v+1$, by the graph cycle-rank formula.
The contributions grouped by $v$ are as follows.
\begin{center}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
$v$ &2&3&4&5&6&7&8&9&10&11&12\\
\midrule
Balanced &0&0&1&3&9&15&30&42&70&90&\!135\\
Unbalanced &0&0&1&3&9&15&30&42&70&90&110\\
\bottomrule
\end{tabular}
\end{center}
Thus the balanced prefix contributes $395$ through edge $36$ and the
unbalanced prefix contributes $370$ through edge $35$.
Equivalently, the Betti sequences agree through step $35$, and the balanced
pivot contributes $25$ at step $36$.

\section{Internal edges}
After all cross edges appear, $X(G)$ is the simplicial join
$X(G[A])*X(G[B])$. If the internal graphs have $c_A,c_B$ components,
the degree-one case of the reduced homology formula for joins over a
field (see also Section~7 of~\cite{BB}) gives
\[
 b(G)=(c_A-1)(c_B-1).
\]
In fact the only tensor factor in degree one is
$\widetilde H_0(X(G[A]);k)\otimes_k\widetilde H_0(X(G[B]);k)$,
since both sides are nonempty.

In each part designate its first vertex as a clique of size one.
A growth step in a part with current clique size $x$ joins its next unused
vertex to the clique in increasing vertex order, taking $x$ edges. The first
of those edges merges two components. The remaining $x-1$ preserve the
component count, so all $x$ snapshots have the same Betti number.
If the part sizes are $a,b$ and the two clique sizes before growth are
$x,y$, a step on $A$ contributes $x(a-x-1)(b-y)$ and one on $B$ contributes
$y(a-x)(b-y-1)$.

For $n=12$, Theorem~31 of~\cite{BB} has $j_n=4$ and gives successive
turning points $(1,1),(4,4),(5,5)$. In the tuple convention of its
equation~(5), a representative grows $A$ to size four, then $B$ to four,
then each to five in that order. For the competitor, grow $B$ to six,
then $A$ to four. In each case finish by growing one part to a connected
graph (the next step in the table), and append every unused edge in
lexicographic order. Throughout this last completion one part stays
connected, hence all subsequent contributions vanish.
\begin{center}
\begin{tabular}{@{}lll r@{}}
\toprule
Pivot & Part grown & Final clique sizes in that part & Contributions\\
\midrule
$K_{6,6}$ & $A$ & $2,3,4$ & $20+30+30$\\
          & $B$ & $2,3,4$ & $8+12+12$\\
          & $A$, then $B$ & $5$ each & $8+4$\\
          & $A$ & $6$ & $0$\\
\midrule
$K_{5,7}$ & $B$ & $2,3,4,5,6$ & $20+32+36+32+20$\\
          & $A$ & $2,3,4$ & $3+4+3$\\
          & $B$ & $7$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
The balanced tail contributes $124$, and the unbalanced tail contributes
$150$. Theorem~31 identifies the balanced optimum up to fiberwise
isomorphism for $n=12$, so every proposed extremizer has the same sum.
The difference is $(370+150)-(395+124)=1$, proving the theorem.
The construction gives a lower bound of $520$ for the unrestricted
optimum on twelve vertices. Its exact value and the smallest order
admitting a counterexample are separate questions.

\paragraph{Reproduction.}
The repository~\cite{code} supplies both edge orders and Betti sequences.
Lean~4 checks the signed boundary calculations at every stage and the
strict inequality. The integer pivots are units, so the independent pivot
columns remain independent and span the boundary images over every field.
The passage from these ranks to homology by rank--nullity and the
identification of the published filtration are outside the formalization.

\end{document}